\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,float,tikz,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks,pdfauthor={Xuyang Peng},pdftitle={Restricted partition rank of products of diagonal tensors}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{appendixlemma}{Lemma}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathcal R}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\CH}{\operatorname{CH}}
\title{Restricted partition rank of products of diagonal tensors}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We establish the linear lower bound suggested by Karam for Naslund's
Problem~13. Over every field, a product of diagonal tensors on $n$ symbols
has restricted partition rank at least $n$ if every allowed partition
splits a diagonal block, and at least $2n-2$ if each splits two or more.
For Naslund's four-variable crossing tensor, OpenAI's sharp common crossing
exponent theorem gives rank $n^{\sqrt2+o(1)}$. For families of at most
five partitions, we prove that the rank is $\Omega(n^{1+\varepsilon})$
for some $\varepsilon>0$ precisely when each partition splits at least two blocks.
\end{abstract}

\section{Introduction}

A diagonal tensor of order at least two on $n$ symbols has partition rank $n$
\cite[Lemma~11]{naslund}. Naslund's Problem~13 asks for the rank of a
product of such tensors when each summand may factor according to any
of a prescribed family of partitions, each splitting at least one
diagonal block \cite{naslund}. If all allowed partitions split the
same block, fixing the labels on the other blocks leaves a single
diagonal and gives the lower bound $n$. In general, different summands
can split different blocks.

Karam proved a lower bound of $n^{c(d)}$, with $c(d)=3^{-2^{d+1}}$
for tensors of order $d$ \cite[Theorem~1.4]{karam}. In his discussion of Naslund's problem
\cite[\S1.2, after Question~1.3]{karam}, he suggested that the rank
could always be at least $n$ and noted the difficulty of proving even
$\Omega(n)$. Theorem~\ref{th:linear} establishes the proposed bound
$n$ over every field, with equality whenever some allowed partition
splits just one block.

Write $[m]=\{1,\ldots,m\}$ for a positive integer $m$. Fix a field $F$,
an integer $d\ge1$, a partition $P$ of $[d]$, and a nonempty family
$\R$ of partitions of $[d]$. For each integer $n\ge1$ and $x\in[n]^d$, put
\[
 D_P(n)(x)=\prod_{B\in P}\mathbf{1}\{x_i=x_j\text{ for all }i,j\in B\}.
\]
The \emph{restricted partition rank} $r(n)=\rk_{\R}D_P(n)$ is the least
number of terms in a decomposition of $D_P(n)$ into products
$\prod_{C\in Q}f_C(x_C)$. Here $x_C=(x_i)_{i\in C}$,
$f_C:[n]^C\to F$, and each term may use any $Q\in\R$.
Coordinatewise linear maps preserve these factorizations, so contracting
positions or restricting alphabets can only decrease rank.
A \emph{cut} is a partition into two parts.
A partition \emph{splits} $B$ if $B$ meets at least two of its parts. Let
$t$ be the minimum number of blocks of $P$ split by a member of $\R$.
Expanding the labels of the split blocks for a minimizing partition gives
$r(n)\le n^t$.

\begin{theorem}\label{th:linear}
Over every field, $r(n)\ge n$ if $t\ge1$, and $r(n)\ge 2n-2$ if $t\ge2$.
For $t=0$ and $t=1$ the exact ranks are $1$ and $n$, respectively.
\end{theorem}

When $t\ge2$, the next question is which families force a superlinear
power of $n$. For Naslund's four-variable crossing tensor, the sharp
crossing theorem of OpenAI yields the exponent $\sqrt2$
(Corollary~\ref{th:cross}). For at most five allowed partitions,
Theorem~\ref{th:five} shows that $t\ge2$ is also sufficient for a
superlinear power bound.

\section{Proof of the linear bounds}

Chen and Zhao \cite[\S4]{chen-zhao} used a top Chern class on the
complement of the determinantal hypersurface to bound the strength of
the determinant. We apply the same obstruction on a product of open
sets, one per nonsingleton block. The coefficient of each block's
hyperplane class records how a factor meets that block.

\begin{proof}[Proof of Theorem~\ref{th:linear}]
Since $r(1)=1$, take $n\ge2$ and work over an algebraic closure of $F$.
Contract each singleton block
with a coordinate covector, so its contribution is $1$. Regard the
remaining tensor as a multilinear form. In a block $B$ of size $b$,
substitute the same vector $u_B$ at its first $b-1$ positions and
$v_B$ at its last. The block evaluates to
$g_B=\sum_{i=1}^n u_{B,i}^{b-1}v_{B,i}$. Let $U_B$ be the open set
$g_B\ne0$ in $\mathbb P^{n-1}\times\mathbb P^{n-1}$.

Let $T$ be the product of these pairs of projective spaces, with hyperplane
classes $X_B,Y_B$ in the $u_B,v_B$ coordinates. Write $Z_B=V(g_B)\subset T$,
so $U=\prod_B U_B=T\setminus\bigcup_B Z_B$. Over the product of all factors
except the $v_B$-space, $Z_B$ is the projective bundle of lines in the
kernel of the surjection $\mathcal O^n\to\mathcal O_{u_B}(b-1)$ given by
$(u_{B,i}^{b-1})_i$. Its relative hyperplane class is $Y_B|_{Z_B}$.
The projective bundle formula thus gives a surjection
$\CH^*(T)\to\CH^*(Z_B)$. By the projection formula the pushforward
from $Z_B$ has image the ideal generated by $[Z_B]=(b-1)X_B+Y_B$.

Every irreducible subvariety of the boundary lies in some $Z_B$. Localization
\cite[Prop.~1.8]{fulton} therefore identifies $\CH^*(U)$ with the quotient
of $\CH^*(T)$ by the sum of these ideals. In the ambient ring the only
relations are $X_B^n=Y_B^n=0$, by the projective bundle formula
\cite[Thm.~3.3(b)]{fulton}. Eliminating $Y_B=-(b-1)X_B$ gives
\begin{equation}\label{eq:chow}
 \CH^*(U)=\mathbb Z[X_B:B\in P,\ |B|\ge2]/(X_B^n:B\in P,\ |B|\ge2).
\end{equation}

Give the positions in $B$ the weights $1,\ldots,1,-(b-1)$ in that
order. In each term choose a part $C$ of its partition that meets some
block in a nonempty proper subset. Its factor is a section of a line
bundle on $U$ with first Chern class $L_C=\sum_B w(B\cap C)X_B$, where
$w$ sums the weights within $B$. Every nonempty proper subset of $B$ has
nonzero weight. Thus each $L_C$ is a nonzero integral linear form.

The chosen sections have no common zero on $U$, since at such a point
every term would vanish and $\prod_B g_B$ is nowhere zero. Together they give a nowhere-vanishing section of the direct
sum of their line bundles. Its top Chern class vanishes, so $\prod_C L_C=0$ in
\eqref{eq:chow}, with one factor per term. A product of $r<n$ nonzero
linear forms is nonzero in the polynomial ring and has degree too low
to meet the ideal $(X_B^n)_B$. Hence $r(n)\ge n$.

Now suppose $t\ge2$. In each term choose two split blocks. From each
choose two positions lying in different parts of the term's partition.
The two edges on the parts admit a common two-coloring that separates
both pairs. Group the factors by color and take one side of this
bipartition as the chosen section. Its linear form involves at least
two variables.

Suppose there are $r\le2n-3$ terms. Color the variables $X_B$
independently red or blue with equal probability. Each form has
monochromatic support with probability at most $1/2$, so some coloring
has fewer than $n$ monochromatic forms. Substitute a generic real
multiple of $X$ for each red variable and of $Y$ for each blue one.
This respects $X_B^n=0$ in $\mathbb R[X,Y]/(X^n,Y^n)$. The product
becomes a nonzero scalar times
\[
     X^aY^b\prod_j(c_jX+d_jY),\qquad a+b<n,\quad c_jd_j\ne0.
\]
After setting $Y=1$, the first and last nonzero coefficients occur at
degrees $a$ and $r-b$. To see why no two consecutive coefficients
between them vanish, put $p(X)=\prod_j(c_jX+d_j)=\sum_i u_iX^i$. All its roots are
real and nonzero. By Descartes' rule of signs, the total number of sign
changes for $p(X)$ and $p(-X)$ is at least $\deg p$. Two successive
nonzero coefficients with degrees differing by $g$ contribute one sign
change in total if $g$ is odd, and either zero or two if $g$ is even.
Each contribution is at most $g$, and the gaps sum to $\deg p$, so
equality holds in every gap. Thus $g\le2$, and each internal zero
$u_i=0$ satisfies $u_{i-1}u_{i+1}<0$.

Vanishing modulo $(X^n,Y^n)$ requires zero coefficients at every degree
in $[r-n+1,n-1]$. This interval contains at least two integers and
meets $[a,r-b]$ since $a,b<n$. It therefore contains a nonzero endpoint
coefficient or two consecutive internal degrees. Both alternatives give
a contradiction.
\end{proof}

\section{The crossing tensor}

Naslund's Problem~12 asks for a superlinear lower bound when
$D(x)=\mathbf 1\{x_1=x_4\}\mathbf 1\{x_2=x_3\}$ and the allowed cuts
are $12\mid34$ and $13\mid24$ \cite{naslund}. Write $P_F(n)$ for its
restricted partition rank. Both cuts split both blocks, so Theorem~\ref{th:linear}
gives $P_F(n)\ge2n-2$. For this particular tensor Green
\cite[Theorem~1]{green} obtains the same bound for all $n$, sharpened to
$2n-1$ for $n\ge4$ and $2n$ for $n\ge5$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,baseline=(current bounding box.center)]
\draw[densely dashed,gray] (-1.25,0)--(1.25,0) (0,-.65)--(0,.65);
\draw[semithick] (-.95,.45)--(.95,-.45) (.95,.45)--(-.95,-.45);
\foreach \x/\y/\s/\pos in {-.95/.45/1/left,.95/.45/2/right,-.95/-.45/3/left,.95/-.45/4/right}
  \fill (\x,\y) circle (1.45pt) node[\pos] {$\s$};
\end{tikzpicture}
\qquad\small Solid lines carry labels. Dashed lines are the allowed cuts.
\end{center}

\pagebreak[3]
The sharp common crossing exponent of OpenAI
\cite[Corollary~6.2]{egast} gives the asymptotic answer in Naslund's notation.

\begin{corollary}\label{th:cross}
Over every field $F$, $P_F(n)=n^{\sqrt2+o(1)}$.
\end{corollary}
\begin{proof}
Allow the two labels to have sizes $p,q$. For splittings $D=A+B$, let
$M(p,q)$ be the minimum of $\max(\rk_{12\mid34} A,\rk_{13\mid24} B)$,
where each rank is a matrix flattening rank. Grouping a decomposition
by cut and expanding each group by matrix rank gives
\[
                M(n,n)\le P_F(n)\le2M(n,n).
\]
Taking both logarithmic wire widths equal to one in the sharp common crossing
exponent theorem \cite[Theorem~4.1 and Corollary~6.2]{egast} gives sizes $p_m,q_m$
with $\log_2 p_m,\log_2 q_m=m+o(m)$ and
$\log_2 M(p_m,q_m)=(\sqrt2+o(1))m$.

Restricting either label shows that $M$ is nondecreasing in each size.
For fixed $0<\eta<1$, take $m_\pm$ to be the integer parts of
$(1\pm\eta)\log_2 n$. For all large $n$, both sizes at $m_-$ are at
most $n$ and both at $m_+$ are at least $n$. These two values bound
$M(n,n)$ from below and above. Letting $\eta\downarrow0$ gives the result.
\end{proof}

\section{At most five allowed partitions}\label{sec:five}

For fixed $F,P,\R$ put $\alpha=\liminf_{n\to\infty}\log_n r(n)$.
The crossing tensor has $t=2$ and $\alpha=\sqrt2$. The threshold for
superlinear growth extends to every family of at most five partitions.

\begin{theorem}\label{th:five}
If $|\R|\le5$, then $\alpha>1$ if and only if $t\ge2$.
In this case $\alpha\ge1+1/20000$ over every field.
\end{theorem}

We use two lower bounds. The first assigns a vector to each cut.
Khoruzhii's complete-graph bound \cite[Theorem~3]{clique} lets a block
of size $b$ supply a shared label of dimension $n^{4/b^2-o(1)}$ on
each edge of $K_b$. Orient the edges and assign a unit vector to each.
For a cut $C$, add the vectors of its crossing edges, with the sign
of their orientation across $C$ and weight $4/b^2$ from their block.
If the sum is $F_C$, the Euclidean price bound \cite{egast} gives
$\alpha\ge\min_C\|F_C\|$ (Lemma~\ref{lem:force}).

For example, suppose two triples are split by every cut. Give each
triangle the unit edge directions of a regular triangle, using orthogonal
planes for the two blocks. Each cut isolates one vertex in each
triangle. The two edge vectors pointing out of that vertex make an angle
of $60^\circ$, so their weighted sum has length $4\sqrt3/9$.
Pythagoras gives $\|F_C\|^2=32/27$ for every cut, however many cuts
are allowed. For at most four cuts and arbitrary block sizes,
Lemma~\ref{lem:four} gives a uniform bound
$\beta_4=16/(9\sqrt3)>1$ whenever every cut splits two blocks.

Deleting a side reduces five cuts to four if each surviving cut still
splits two blocks. For this lower bound we may extend scalars to the algebraic closure.

\begin{lemma}\label{lem:delete}
Suppose a decomposition has $r$ terms, of which $r_U$ use a cut
$U\mid U^c$ splitting two blocks $A,B$. Put
$k=\max\{1,\lceil 2r_U/n\rceil\}$. If $k\le n/2$, the product of the
surviving blocks on $U^c$, with alphabet $\lfloor n/2\rfloor$, has rank
at most $k^2(r-r_U)$ for the restrictions of the other cuts.
\end{lemma}
\begin{proof}
Keep one position of $A$ and one of $B$ on $U$. In each block
contained in $U$, fix one position to a single label. Contract the
remaining discarded positions with all-ones covectors. The $U$-factors of the
$r_U$ terms are now matrices. To annihilate them, index the alphabet
from $0$ to $n-1$, choose distinct nonzero elements $z_0,\ldots,z_{k-1}$
of the infinite algebraic closure, and contract with the matrix
\[
                  W(i,j)=\sum_{h=0}^{k-1}z_h^i c_{hj}.
\]
Orthogonality to the $U$-factors imposes at most $r_U$ linear constraints.
The solution space has dimension at least $kn-r_U$ and hence at least
that many active coordinates. Some row $h_0$ has at least $n-r_U/k\ge n/2$
active coordinates, all nonzero at a generic solution.

Contraction kills the chosen group and weights the target by $W(i,j)$.
Since $W$ is a sum of $k$ separable matrices, each surviving term costs at most $k$ terms.
For $0\le s<k$, read every surviving $A$ index at $i+s$ for
$0\le i\le n-k$. Each shift is a product of local maps, preserving
every cut factorization. Vandermonde inversion on $(z_h^s)_{s,h}$
combines the $k$ weights $W(i+s,j)$ to give $z_{h_0}^ic_{h_0j}$.
This costs a further factor of $k$. Restrict each label to
$\lfloor n/2\rfloor$ values with nonzero weight and rescale one
position in each of $A,B$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:five}]
Theorem~\ref{th:linear} settles $t\le1$. For $t\ge2$, choose two split
blocks in each allowed partition and coarsen it to a cut preserving
both splits, as in the proof of Theorem~\ref{th:linear}. Every original
factorization respects its chosen cut. If at most four distinct cuts
remain, the bound $\beta_4$ applies.

Designate two split blocks per cut and fix the labels of all other blocks.
In each designated block retain a minimal set of positions still split
by its designated cuts. Contract the discarded positions with all-ones
covectors. If $b\ge3$ positions remain, each must be isolated by a
distinct designated cut, or it could be removed. Thus $b\le5$ and
the block accounts for at least $b$ of the ten designations.

If a retained block is a pair, its edge alone has norm one on every
cut crossing it. An orthogonal contribution from another split block
increases the norm on those cuts, while the four-cut bound handles the
cuts missing the pair (Appendix~\ref{sec:pair}). Otherwise there are
at most three blocks. With three, their sizes are $(3,3,3)$ or $(3,3,4)$.
The triangle calculation above handles the first case. For the second,
tilting the triangle planes toward the tetrahedron gives squared norm
greater than $1.01$ on every cut (Appendix~\ref{sec:three}).

With two blocks, both are split by all five cuts. The sizes $(3,3)$ and
$(3,4)$ admit direct geometric bounds. For the other four size pairs,
Appendix~\ref{sec:two} enumerates 299 configurations up to relabeling.
In 225 of them one can delete a side while all four remaining cuts
still split both surviving blocks. If $r\le n^{1+\delta}$ along a
subsequence with $0\le\delta<1$, Lemma~\ref{lem:delete} gives
$k=O(n^\delta)$ and hence
\[
       \lfloor n/2\rfloor^{\beta_4-o(1)}
                  \le k^2(r-r_U)=O(n^{1+3\delta}).
\]
Consequently the exponent in these cases is at least
$1+(\beta_4-1)/3$. Of the remaining configurations, 73 admit rational
matrices giving $\|F_C\|^2>1.005$ on all five cuts. For the last we use
unequal edge weights. The smallest bound comes from a retained pair
(Appendix~\ref{sec:pair}) and exceeds $1+1/20000$.
\end{proof}

\medskip
\noindent\emph{Question.} For an arbitrary fixed family of allowed
partitions, does $t\ge2$ imply $\alpha>1$?

\appendix
\section{Geometric bounds and finite cases}\label{app:five}

\subsection{A geometric bound for four cuts}\label{sec:four-cuts}

An edge of dimension $q$ carries the tensor $\sum_{i=1}^q e_i\otimes e_i$
at its two endpoints. In a graph tensor the edges carry independent labels.
A diagonal on $b$ positions with alphabet $n$ can supply a complete graph
on those positions with edge dimensions $n^{4/b^2-o(1)}$ by local linear
maps. Indeed, Khoruzhii's bound on the asymptotic tensor rank of the
complete graph with edge dimension $2$ is $2^{b^2/4}$
\cite[Theorem~3]{clique}. Its $m$th power therefore has rank at most
$2^{m(b^2/4+o(1))}$, and a tensor of rank at most $n$ is a local image
of the $n$-symbol diagonal. Taking powers and restricting labels gives
the claim for every sufficiently large $n$. More generally, for
positive rational masses $p_i$ summing to one, the edge $ij$ can have
dimension $n^{4p_ip_j-o(1)}$. For a common denominator $D$, group
the vertices of $K_D$ into sets of sizes $Dp_i$ and discard edges
within each set. Separate constructions can also be made on disjoint
fractions of a label by restricting it to a Cartesian product.

\begin{appendixlemma}\label{lem:force}
Suppose these maps supply edges of dimension $q_e=n^{w_e+o(1)}$. Orient
each edge $e$ and assign it a unit vector $u_e$. For each cut $C$ fix
one side and put $s_{Ce}=1$ or $-1$ when the head or tail alone lies
on that side, and $s_{Ce}=0$ otherwise. Then
\[
      \alpha\ge\min_C\|F_C\|,\qquad F_C=\sum_e s_{Ce}w_e u_e.
\]
\end{appendixlemma}
\begin{proof}
Use the Euclidean tensor price of \cite[Theorem~1.1 and (2.3)]{egast},
with logarithms to base two. A shared label of dimension $q$ at two
sites costs their distance times $\log q$. Independent labels have
additive prices, local linear maps are free, and a sum of a fixed
number of tensors on fixed sites costs at most their largest price
plus $O(1)$.

Place the head and tail of each edge at $u_e$ and $-u_e$. The target
price is $2\sum_e\log q_e$. Applying the local maps to a length-$r$
decomposition of $D_P(n)$ gives one for the graph tensor on the same cuts.
Group its terms by cut. On a given cut the corresponding sum has matrix rank at
most $r$. Produce its factors at sites $\delta v$ and $-\delta v$, using a shared
label of dimension $r$, then send each output index to its terminal.
Here $\delta>0$ and $v=F_C/\|F_C\|$ (a zero cut vector gives a trivial
bound). Compared with producing both factors at the origin, the
sending cost drops by $2\delta\|F_C\|\log n-O(\delta^2\log n)-o(\delta\log n)$,
by $\|u-\delta v\|\le1-\delta\langle u,v\rangle+\delta^2/2$ for unit vectors.
The shared label adds $2\delta\log r$. If every group cost less than the
target by more than the fixed sum overhead, their sum could not give
the target. Taking $\delta=(\log n)^{-1/2}$ yields the inequality.
\end{proof}

For uniform masses on $b$ positions take simplex edge directions
$(e_i-e_j)/\sqrt2$. The contribution of a side $J$ to its cut vector is
\begin{equation}\label{eq:simplex}
 \frac{2\sqrt2}{b}\left(\mathbf1_J-\frac{|J|}{b}\mathbf1\right),
 \qquad\text{of squared norm }\frac{8|J|(b-|J|)}{b^3}.
\end{equation}

\begin{appendixlemma}\label{lem:four}
For at most four cuts each splitting at least two blocks, the constructions
of Lemma~\ref{lem:force} give $\min_C\|F_C\|\ge16/(9\sqrt3)$.
\end{appendixlemma}
\begin{proof}
Discard unsplit blocks by fixing a label. In every other block retain a
minimal set of positions preserving all its splits, contracting the rest
with all-ones covectors. If at least three positions remain, minimality
requires each to be isolated by a distinct cut. Thus at most four remain.

Encode a retained position $i$ by its membership bit in each cut,
forming a vector $x_i\in\{0,1\}^L$, $L\le4$. For every clique edge use
direction $(x_i-x_j)/\|x_i-x_j\|$ in the \emph{same} space for all
blocks. The signatures within a minimal retained set are distinct. The
component of the cut vector in the coordinate indexed by that cut is a sum
of positive contributions. A crossing edge adds $4/(b^2\sqrt{d_{ij}})$,
where $d_{ij}$ is the Hamming distance of its endpoints.

For a retained pair distinguished in at most three cuts the contribution
is at least $1/\sqrt3$. For a triple each of its three positions must be
isolated at least once. If there are four splitting cuts the isolation
multiplicities are $2,1,1$, and otherwise they are $1,1,1$. The distance
of two signatures is the sum of their isolation multiplicities, at most
three. The two crossing edges in each splitting cut contribute at
least $8/(9\sqrt3)$. For four retained positions each cut isolates a
different position. The three crossing edges have Hamming distance two,
giving $3/(4\sqrt2)$.

Each of these quantities is at least $8/(9\sqrt3)$. Every cut splits
at least two retained blocks. This proves the claimed bound, except if some
retained pair is distinguished in all four cuts. In that case use the
full wire on that pair and the orthogonal regular-simplex directions of
\eqref{eq:simplex} on the other retained blocks. Every cut splits
at least one other block of size at most four, so $\|F_C\|^2\ge 1+3/8$ on every cut.
\end{proof}

\subsection{A retained pair}\label{sec:pair}
Use the pair as a unit wire. In every other block restrict the label to
$[N_1]\times[N_2]$, with $N_1=\lfloor n^{49/50}\rfloor$ and
$N_2=\lfloor n^{1/50}\rfloor$. Its diagonal factors accordingly.
If any cuts miss the wire, there are at most four and each splits two
other blocks. Apply Lemma~\ref{lem:four} to these cuts on the $N_1$
factors alone, tensoring each local map (including label fixings and
contractions) with the identity on the $N_2$ factor. Use the $N_2$
factors for regular simplices. Place the simplices, the wire, and the
first construction in mutually orthogonal spaces.

Each cut crossing the wire splits another block of size two to five.
Its simplex contributes squared norm at least $32/125$ in units of
$\log N_2$, by \eqref{eq:simplex}. The two types of cuts thus give
\[
  \alpha\ge\min\left\{\frac{49}{50}\cdot\frac{16}{9\sqrt3},\,
              \sqrt{1+\frac{32}{125\cdot50^2}}\right\}>1+\frac1{20000}.
\]

\subsection{Three blocks}\label{sec:three}
For sizes $(3,3,4)$ the designation counts must be $3,3,4$.
Write $a=4/\sqrt{27}$ for a triangle singleton
norm and $b_0=\sqrt{3/8}$ for a tetrahedron singleton norm.
The four designated cuts of the four-block isolate four different
vertices. Each triple occurs together with the four-block on exactly
two designated cuts. The triple's two singleton vertices on those
cuts are distinct as well.

Place the regular tetrahedron in $V$. For each regular triangle plane
$E$, let $u_1,u_2$ and $v_1,v_2$ be the signed unit cut vectors of the
triangle and tetrahedron on the same sides of their two designated cuts. Define $L:E\to V$ by $L u_i=v_i/20$.
The Gram matrix of $(u_1,u_2)$ has least eigenvalue $1/2$, and the
Gram matrix of two unit vectors has largest eigenvalue at most two.
Hence $\|L\|\le1/10$. Embed $E$ isometrically using components
$L$ and $(I-L^\mathsf TL)^{1/2}$ in $V$ and a fresh private space.
Use different private spaces for the two triples.

When only one triple is split, that triple and the four-block
are the designated pair. The squared cut norm is
$a^2+b_0^2+2ab_0/20>1.01$.
When both triples split, their cross term in the squared norm is at least $-2a^2/100$.
If the tetrahedron does not split, the squared norm is thus at
least $2a^2(1-1/100)>1.17$. Otherwise its norm lies between
$b_0$ and $1/\sqrt2$, and its cross terms with the triangles have absolute sum at most
$4a/(10\sqrt2)$. The squared norm is then at least
$2a^2(1-1/100)+b_0^2-4a/(10\sqrt2)>1.3$.

\subsection{Two blocks}\label{sec:two}
Write $p\le q$ for the block sizes. Two triples are handled in Section~\ref{sec:five}.

\paragraph{Sizes $(3,4)$.}
Among five cuts some four-block position is
isolated at most once. Distinguish this position $B_0$. If it is isolated once, let $A_0$ be
the isolated triple position on that cut. Otherwise take any $A_0$.
Fix the relative orientation of the cut isolating $A_0,B_0$ if present.
We construct directions for this cut and all cuts not isolating $B_0$.

Use masses $(1-x,x/2,x/2)$ on $A$ and $(u,(1-u)/3,(1-u)/3,(1-u)/3)$
on $B$, putting the first mass at the distinguished position in each block. Write
\[
 x=0.652,\quad u=0.1455,\quad y_A=0.885,\quad y_B=0.695,\quad c=0.43.
\]
Thus the ordinary edge widths and the distinguished-to-ordinary widths
are respectively $d_A=x^2$, $s_A=2x(1-x)$, $d_B=4(1-u)^2/9$,
$s_B=4u(1-u)/3$. Take unit axes $U,V$ with $\langle U,V\rangle=c$.
A line with unit vector $e$ and a plane with centered regular-triangle
unit vectors $v_1,v_2,v_3$ are orthogonal to these axes and to each other.
Summing the signed incident edges at each vertex gives
\[
 \begin{aligned}
 F_{A_0}&=2a_A U, &\qquad F_{A_1},F_{A_2}&=\pm T e-a_A U,\\
 F_{B_0}&=3a_B V, &\qquad F_{B_j}&=H v_j-a_B V\quad(1\le j\le3),
 \end{aligned}
\]
where
\[
 a_A=s_Ay_A,\quad T=d_A+s_A\sqrt{1-y_A^2},\qquad
 a_B=s_By_B,\quad H=\sqrt3\,d_B+s_B\sqrt{1-y_B^2}.
\]
For example the three ordinary $B$ edges use directions
$(v_i-v_j)/\sqrt3$, and the spoke at its ordinary end uses
$(1-y_B^2)^{1/2}v_j-y_B V$. The two $A$ spokes use
$\pm(1-y_A^2)^{1/2}e-y_A U$, and the ordinary $A$ edge uses $\pm e$.
Reverse all $B$ directions if necessary so the prescribed cut uses
$F_{A_0}+F_{B_0}$. Each balanced split has a side with two ordinary
$B$ positions. Thus both signs are needed for the four rows of
Table~\ref{tab:three-four} involving an ordinary $B$ side, and the
plus sign for the first row. Each of these entries exceeds $1.003$.

\begin{table}[H]
\centering
\caption{Lower bounds for the squared cut norms at sizes $(3,4)$.}\label{tab:three-four}
\begin{tabular}{llrr}
\toprule
Triple side & Four-block side & $\|F_A+F_B\|^2$ & $\|F_A-F_B\|^2$\\
\midrule
$A_0$ & $B_0$ & 1.0033 & 0.5258\\
$A_0$ & ordinary singleton & 1.0429 & 1.2021\\
$A_0$ & two ordinary positions & 1.0032 & 1.3215\\
ordinary & $B_0$ & 0.5663 & 0.8051\\
ordinary & ordinary singleton & 1.0834 & 1.0038\\
ordinary & two ordinary positions & 1.1630 & 1.0039\\
\bottomrule
\end{tabular}
\end{table}

To obtain the entries, write the two side vectors as $t_A U+v$ and $t_B V+w$,
with transverse components $v\perp w$. Their squared sum or difference is
$t_A^2+t_B^2\pm2ct_A t_B+\|v\|^2+\|w\|^2$.
The possible pairs $(t_A,\|v\|)$ are $(2a_A,0),(-a_A,T)$, and
$(t_B,\|w\|)$ are $(3a_B,0),(-a_B,H),(-2a_B,H)$. In $T,H$, round each
square root down to eight decimal places, then round the resulting
squared norm down to four. All roundings use rational comparisons
since $\lfloor 10^8\sqrt z\rfloor$ is the largest integer $h$ with
$h^2\le10^{16}z$.

\paragraph{The four remaining size pairs.}
Represent each block of size $m$ by an $m\times5$ binary matrix. A
column records one side of a cut. Generate the following lists and
allow either orientation independently in each column.
\begin{itemize}
\item For $m=3,4,5$, take all five-tuples of singleton columns that
use every row as a singleton.
\item For $m=4$, also take four distinct singleton columns and one
two-element column in all orders. The two-element column may be any
pair containing row one, since its complement is allowed.
\end{itemize}
Minimality forces each row to occur as an isolated position in some
cut, so these lists exhaust the possibilities. Sort each matrix's rows
by the integer $\sum_{j=1}^5 2^{j-1}r_j$ for a row $(r_1,\ldots,r_5)$,
and remove duplicate matrices.
On the resulting sets $S_m$, the group $G$ permutes and complements
columns, re-sorting rows. It acts simultaneously on a pair of blocks.

For a representative $(A,B)$, first test each column $j$ and each
bit $e$. Retain only rows whose $j$th bit is $e$ in each block. If
every other column still takes both values in both blocks, deletion
applies by Lemma~\ref{lem:delete}. Otherwise use the following rational
construction with regular simplices on the two blocks.

For columns $a_j$ of $A$ and $b_j$ of $B$, set
$X_j=pa_j-|a_j|\mathbf1$ and $Y_j=qb_j-|b_j|\mathbf1$, where
$|a_j|,|b_j|$ count ones. For a $p\times q$ contraction $K$, embed the
two simplex spaces by $z\mapsto(z,0)$ and
$w\mapsto(Kw,(I-K^{\mathsf T}K)^{1/2}w)$. By \eqref{eq:simplex} the
squared norm on cut $j$ is
\begin{equation}\label{eq:gram}
 L_j(K)=s_j+\gamma X_j^{\mathsf T}K Y_j,\qquad
 s_j=\frac{8\|X_j\|^2}{p^4}+\frac{8\|Y_j\|^2}{q^4},\qquad
 \gamma=\frac{16}{p^2q^2}.
\end{equation}
To bring the five values close to $1.01$, take $K$ in the span of
$X_iY_i^{\mathsf T}$. Their Gram matrix is
$\Gamma_{ij}=(X_i^{\mathsf T}X_j)(Y_i^{\mathsf T}Y_j)$. Put
\[
 d_j=(1.01-s_j)/\gamma,\qquad
 \lambda=(I_5+\Gamma)^{-1}d,\qquad
 K=\sum_{i=1}^5\lambda_i X_iY_i^{\mathsf T}.
\]
The identity term makes the system invertible even for dependent columns.
Equation~\eqref{eq:gram} now gives $L_j(K)=1.01-\gamma\lambda_j$.
Accept the construction if every leading principal minor of
$I_p-KK^{\mathsf T}$ is positive and $\gamma\lambda_j<1/200$ for every
$j$. Then $\|K\|<1$ and all five squared norms exceed $1.005$.

To reproduce both tables and the numerical checks in
Appendices~\ref{sec:pair}--\ref{sec:two}, run
\texttt{python3 anc/certificate.py} from the extracted archive root
(Python~3.8 or later). Enumerate Table~\ref{tab:cases} in two steps.
\begin{enumerate}
\item Take the lexicographically least $A$ in each $G$-orbit of $S_p$.
For this $A$, take the least $B$ in each orbit of $S_q$ under the
stabilizer $G_A$. This gives one pair per simultaneous orbit.
\item Count a deletion if a side passes the deletion test. Otherwise form
$K$ and count a contraction if all $p$ leading minors are positive and all five cut inequalities hold.
The sole remaining pair is displayed below.
\end{enumerate}

\begin{table}[H]
\centering
\caption{Cut configurations up to row relabeling and simultaneous cut symmetry.}
\label{tab:cases}
\begin{tabular}{lrrrr}
\toprule
Sizes & Orbits & Deletion & Rational contraction & Weighted clique\\
\midrule
$(3,5)$&24&14&10&0\\
$(4,4)$&248&189&58&1\\
$(4,5)$&21&17&4&0\\
$(5,5)$&6&5&1&0\\
\midrule
Total&299&225&73&1\\
\bottomrule
\end{tabular}
\end{table}

For example, at sizes $(5,5)$ each cut isolates one position in each
block. Order the rows of each block by their isolating cut. The six
orbits are indexed by the number of matched singletons on the same
side. Any such pair can be deleted. In the remaining orbit
$Y_j=-X_j$ for all $j$, and $K=-I_5$ already gives
$L_j(K)=128/125$ by \eqref{eq:gram}.

\paragraph{The last representative.}
The rows of the exceptional pair in Table~\ref{tab:cases} are
\[
 A=\begin{pmatrix}0&0&0&0&0\\1&1&0&0&0\\1&0&1&0&0\\1&0&0&1&1\end{pmatrix},
 \qquad
 B=\begin{pmatrix}0&1&0&1&0\\0&0&1&1&0\\1&1&1&1&0\\0&1&1&0&1\end{pmatrix}.
\]
The first four cuts match the isolated $A$ rows $1,2,3,4$ with the
isolated $B$ rows $3,2,1,4$, respectively, on opposite sides.
The fifth isolates row four in both blocks on the same side.
Give the repeated singleton mass $1/3$ in each block and each
other vertex mass $2/9$. The resulting edge widths are $4p_ip_j$ by Section~\ref{sec:four-cuts}.
Take orthogonal axes $U,V$ perpendicular to a plane with regular
triangle unit vectors $v_1,v_2,v_3$. Use matching ordinary vertex
directions $v_j$ on $A$ and $-v_j$ on $B$. The edge directions below give vertex vectors
\[
     3\beta U,\quad H_0v_j-\beta U\quad\text{on }A,\qquad
     3\beta V,\quad -H_0v_j-\beta V\quad\text{on }B
\]
with $\beta=32/135$ and $H_0=16\sqrt3/81+8/45$. Indeed the special
edge width is $8/27$, with ordinary-end components $3/5$ along
the triangle direction and $-4/5$ along its block axis. The
ordinary edge width is $16/81$, directed along the normalized
difference of triangle vectors. Both signs of the special pair
give square $18\beta^2>1.01$. Each remaining cut gives square
$4H_0^2+2\beta^2>1.01$.

\end{document}